\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\LT@output}{\vss}{\vskip 0pt plus 1fil minus 1000pt}{}{}
\patchcmd{\LT@output}{\vss}{\vskip 0pt plus 1fil minus 1000pt}{}{}
\makeatother
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Balanced square decompositions of n! and a stopping prime of order n\textasciicircum(1/3)},pdfauthor={Ata \.{I}brah\.{\i}m Tek\.{\i}n}}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\fl}[1]{\left\lfloor #1 \right\rfloor}

\newcommand{\ps}{p^{*}}
\newcommand{\Pp}{P^{+}}

\title[Balanced square decompositions of $n!$]{Balanced square decompositions of $n!$\\ and a stopping prime of order $n^{1/3}$}
\author{Ata \.{I}brah\.{\i}m Tek\.{\i}n}
\address{Independent researcher, Birmingham, United Kingdom}
\urladdr{https://orcid.org/0009-0004-7253-5941}

\begin{document}

\begin{abstract}
Write $n!=au^{2}$ with positive integers $a\le u$. We ask how small the common part of $a$ and $u$ can be. Let $\ps(n)$ be the least possible value of the largest prime factor of $\gcd(a,u)$. We show that $\ps(n)$ exists exactly when $n\notin\{2,3,4,5,7,8,13\}$ and that $\ps(n)/n^{1/3}\to e^{\gamma+2/3}/2$. For large $n$ the minimal value $G_n$ of $\gcd(a,u)$ is the product of the primes $p\le \ps(n)$ whose exponent in $n!$ is odd and at least $3$, and $\log G_n\sim \tfrac14 e^{\gamma+2/3}\,n^{1/3}$. The main results are formally proved in Lean~4, using the cutoff characterization of $\ps(n)$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
A positive integer $N$ can in general be written as $N=au^{2}$ in several ways; the choice with $a$ square-free is unique, and for $N=n!$ the asymptotic size of this square-free part was determined by Broughan~\cite{Broughan}. The parity of the exponents $e_p=v_p(n!)$, which decides which primes enter the square-free part, has been studied since a question of Erd\H{o}s and Graham answered by Berend~\cite{Berend}; see also \cite{Chen,ChenZhu,LucaStanica,SanderParity}.

In this paper we drop the requirement that $a$ be square-free and impose a size condition instead.

\begin{definition}\label{def:feasible}
Let $n\ge 1$. A pair $(a,u)$ of positive integers is \emph{feasible} for $n$ if $au^{2}=n!$ and $a\le u$.
\end{definition}

In a feasible pair $a$ is at most $(n!)^{1/3}$ (Lemma~\ref{lem:cube}), whereas the square-free part of $n!$ is much smaller than that for large $n$, so feasible pairs are plentiful. They differ in how much $a$ and $u$ have in common. A prime $p$ with $e_p$ odd must divide $a$. If it does not divide $u$, the whole power $p^{e_p}$ sits in $a$, which is expensive when $e_p$ is large; if it divides both, $a$ can be made smaller. For large $n$ the size condition $a\le u$ cannot be met with $a$ and $u$ coprime (this follows from Theorem~\ref{thm:limit} below), so some primes have to be shared. We ask how little sharing is enough, in two senses: how small the largest shared prime can be, and how small $\gcd(a,u)$ can be.

\begin{example}\label{ex:22}
For $n=22$ the primes with odd exponent at least $3$ are $2,3,7$, with exponents $19,9,3$. If only the prime $2$ is shared, the smallest possible $a$ is $56\,697\,157\,062>u=140\,800$. Sharing $3$ alone or $7$ alone helps even less, because sharing $p$ divides the smallest possible $a$ by $p^{e_p-1}$ and $2^{18}>3^{8}>7^{2}$. If $2$ and $3$ are shared, one can take $a=8\,641\,542\le u=11\,404\,800$, with $\gcd(a,u)=6$. So $\ps(22)=3$ and $G_{22}=6$: no feasible pair for $n=22$ has a smaller greatest common divisor or a smaller largest common prime.
\end{example}

\subsection{Results}
For an integer $m\ge1$ let $\Pp(m)$ denote its largest prime factor, with $\Pp(1)=0$.

\begin{definition}\label{def:main}
For $n\ge1$ such that a feasible pair exists, put
\begin{align*}
\ps(n)&=\min\{\Pp(\gcd(a,u)) : (a,u)\ \text{feasible for}\ n\},\\
G_n&=\min\{\gcd(a,u) : (a,u)\ \text{feasible for}\ n\}.
\end{align*}
We call $\ps(n)$ the \emph{stopping prime} of $n$ (it may be $0$). A prime $p$ is a \emph{candidate} for $n$ if $e_p$ is odd and $e_p\ge3$.
\end{definition}

Throughout, $\gamma$ is the Euler--Mascheroni constant and
\[
C=\tfrac12\,e^{\gamma+2/3}=1.73452768905\ldots
\]

\begin{theorem}[Existence]\label{thm:exist}
A feasible pair exists if and only if $n\notin\{2,3,4,5,7,8,13\}$. If $\ps(n)>0$, then $\ps(n)$ is a candidate prime for $n$.
\end{theorem}

\begin{theorem}[Stopping limit]\label{thm:limit}
We have
\[
\lim_{n\to\infty}\frac{\ps(n)}{n^{1/3}}=C.
\]
\end{theorem}

\begin{theorem}[Structure of the minimal common divisor]\label{thm:structure}
For all sufficiently large $n$,
\[
G_n=\prod_{\substack{p\le \ps(n)\\ p\ \text{candidate}}}p ,
\]
and the minimum is attained by a feasible pair whose common primes are exactly the candidates up to $\ps(n)$.
\end{theorem}

\begin{theorem}[Growth]\label{thm:growth}
We have
\[
\lim_{n\to\infty}\frac{\log G_n}{n^{1/3}}=\frac{C}{2}.
\]
\end{theorem}

In particular $\gcd(a,u)>n^{2}$ for every feasible pair once $n$ is large. This gives a short proof of a statement about the Brocard--Ramanujan equation $n!+1=m^{2}$; the statement itself is not new, as we explain after it.

\begin{corollary}\label{cor:brocard}
There is $N$ such that the following holds for all $n\ge N$. Suppose $n!+1=m^{2}$ and $n!=Dz^{2}$ with integers $m\ge1$, $D\ge2$, $z\ge1$, and let $(x_1,y_1)$ be the fundamental solution of $x^{2}-Dy^{2}=1$. Then
\[
(m,z)=(x_1,y_1)\qquad\text{or}\qquad (m,z)=(x_1^{2}+Dy_1^{2},\,2x_1y_1).
\]
\end{corollary}

Theorems \ref{thm:limit}--\ref{thm:growth} and Corollary~\ref{cor:brocard} are asymptotic, and our proofs give no explicit threshold; for the formula of Theorem~\ref{thm:structure}, Section~\ref{sec:numerics} reports a numerical check for all $n\le10^{6}$. Corollary~\ref{cor:brocard} restricts where a large solution could sit; it does not decide whether one exists. It is not a new result. For square-free $D$, to which the general case reduces, it was stated in a preprint of Anand~\cite{Anand} posted in October 2026, and preprints posted in December 2026 announce that the equation has no solution with $n>7$ \cite{Berish,Onishi}, in which case the corollary is vacuous. We include it as an application of Theorem~\ref{thm:growth}; see Section~\ref{sec:brocard}.

\subsection{Notation}
The letter $p$ always denotes a prime. We write $e_p=v_p(n!)$, suppressing $n$, and $s_p(n)$ for the sum of the digits of $n$ in base $p$. As usual $\theta(x)=\sum_{p\le x}\log p$, $\psi(x)=\sum_{p^{k}\le x}\log p$, $\pi(x)$ counts primes, $H_k=\sum_{i\le k}1/i$, $\{y\}$ is the fractional part of $y$, and $X=n^{1/3}$. All limits are for $n\to\infty$ through the integers.

\subsection{Method, and where the constant comes from}
For an integer $b\ge0$ let
\begin{equation}\label{eq:A}
A_n(b)=\prod_{\substack{p\le b\\ e_p\ \mathrm{odd}}}p\ \prod_{\substack{p> b\\ e_p\ \mathrm{odd}}}p^{e_p}.
\end{equation}
This is the smallest $a$ among decompositions whose common primes do not exceed $b$ (Lemma~\ref{lem:Amin}), so $\ps(n)$ is the least $b$ with $A_n(b)^{3}\le n!$; we call this the \emph{cutoff characterization} of $\ps(n)$. The problem becomes the estimation of $\log A_n(b)$, which is, up to the negligible contribution of the primes $p\le b$, the sum of $e_p\log p$ over the primes $p>b$ with $e_p$ odd.

For $p>\sqrt n$ one has $e_p=\fl{n/p}$, which is odd on the intervals $(n/(m+1),n/m]$ with $m$ odd; after division by $n$ the interval with index $m$ carries weight about $1/(m+1)$, and the sum of $1/(m+1)$ over the odd $m<\sqrt n$ is half of a harmonic sum, which produces $\gamma$. For $n^{1/3}<p\le\sqrt n$ one has $e_p=\fl{n/p}+\fl{n/p^{2}}$, and a theorem of Sander~\cite{Sander} on the distribution of the fractional parts $\{n/2p\}$ and $\{n/2p^{2}\}$ shows that half of the weight $\sum (n/p)\log p$ is carried by odd exponents. (The proof in Section~\ref{sec:limit} separates the two ranges at a point other than $\sqrt n$, for technical reasons.) Together, for fixed $t\ge 1$,
\begin{equation}\label{eq:heur}
\frac{\log A_n(\fl{tX})}{n}=\frac12\Bigl(\frac23\log n-\log t+\gamma-\log 2\Bigr)+o(1),
\end{equation}
while Stirling's formula gives $\log(n!)/(3n)=\tfrac13(\log n-1)+o(1)$. The terms in $\log n$ cancel: at the scale $n^{1/3}$ the two sides balance to first order, and the position of the threshold inside this scale is decided by the second-order terms. Equating them gives $\log t=\gamma+\tfrac23-\log2$, that is $t=C$. First-order results on the distribution of the weights $e_p\log p$ in ranges $n^{\alpha}<p\le n^{\beta}$ do not determine this constant: the estimate of the recent preprint \cite[Theorem~1.1]{Ma} leaves an error of size $o(n\log n)$, whereas Proposition~\ref{prop:main} isolates the term of order $n$.

Theorem~\ref{thm:structure} needs a different idea. It suffices to consider the decompositions determined by a set $S$ of shared candidates (Lemma~\ref{lem:normal}), and sharing $p$ lowers $\log a$ by $W(p)=(e_p-1)\log p$. We show that $W$ is strictly decreasing along the candidates up to a constant multiple of $n^{1/3}$ and dominates all later candidates there, so the cheapest way to reach the threshold, in terms of the product of the shared primes, is to take the candidates in increasing order. For general integers in place of $n!$ the corresponding statement can fail (Remark~\ref{rem:17496}).

\subsection{Related work}\label{sec:related}
Broughan~\cite{Broughan} determined the order of the square-free part of $n!$, which is $A_n(n)$ in our notation; the other endpoint $A_n(0)$ is $n!$ divided by its largest unitary square divisor (sequence A374988 in~\cite{OEIS}). Broughan and Casey~\cite{BroughanCasey} studied the primes lying in the union of the intervals on which $\fl{x/p}$ is odd. The parity patterns of $e_p$ for a fixed set of primes are treated in \cite{Berend,Chen,ChenZhu,LucaStanica,SanderParity}; there $n$ varies and the primes are fixed, whereas here $n$ is fixed and the primes range up to $n$. Levy~\cite{Levy} proves that, for each prime $p$, $p^{e_p}>q^{e_q}$ for all primes $q>p$ once $n$ is large in terms of $p$; Lemma~\ref{lem:order} is an ordering statement of the same kind, for the weights $W(p)$ and uniform in $p\le Bn^{1/3}$. Alexeev et al.~\cite{Tao} factor $n!$ into $n$ factors that are all large, a constrained decomposition problem of a different kind. The equidistribution input we use is due to Sander~\cite{Sander}. The sequences A055204 (the square-free part of $n!$) and A055230 (the greatest common divisor of the square-free part of $n!$ and the largest square dividing $n!$, which is the product of all candidates) are the closest entries we found in the OEIS~\cite{OEIS}. We did not find the quantity $\ps(n)$, the constant $C$, or Theorems \ref{thm:structure} and \ref{thm:growth} in the literature; the search (completed on 21 December 2026) was carried out with Claude (see Section~\ref{sec:method}) and covered zbMATH Open, arXiv, the OEIS, Zenodo and the papers citing \cite{Berend,Broughan,Sander}. For Corollary~\ref{cor:brocard}, which is not new, see Section~\ref{sec:brocard}.

\subsection{Organization}
Section~\ref{sec:method} states how this work was produced and verified. Section~\ref{sec:prelim} contains the elementary reductions and the two analytic results we quote. Sections \ref{sec:exist}--\ref{sec:growth} prove Theorems \ref{thm:exist}--\ref{thm:growth}, Section~\ref{sec:brocard} proves Corollary~\ref{cor:brocard}, Section~\ref{sec:numerics} reports computations, Section~\ref{sec:formal} describes the formal verification, and Section~\ref{sec:final} contains final remarks and open questions. Appendix~\ref{app:small} lists $\ps(n)$ and $G_n$ for $n\le24$.

\section{AI use statement and methodology}\label{sec:method}

\noindent\emph{Machine contribution statement.} The proofs in this paper, the derivation of the formula and most of the computations are due to AI systems (GPT Astra 6.2, OpenAI; Claude Fable 5.2 and Claude Opus 5.5, Anthropic), working under the author's direction. The main results have been formally proved in Lean~4, using the cutoff characterization of $\ps(n)$ (Section~\ref{sec:formal}).

\smallskip
\noindent\emph{Author's contribution.} The author began this work out of curiosity about unsolved problems such as Brocard's. The author noticed similarities between different factorial examples and asked the AI system to test whether the pattern seen in small examples persists for larger factorials. Comparing the greatest common divisor found in one example with the value predicted by the formula, the author asked what exactly the formula explains, and raised the question of whether a similar result was already known and what might be new. The author also showed the examples to a mathematics teacher and brought the teacher's comments on how the prime factors are distributed between $a$ and $u^{2}$ into the discussion.

\smallskip
\noindent\emph{Details.} The following table records who produced each component.

\begingroup\renewcommand{\theHtable}{method.\arabic{table}}%
\begin{longtable}{p{0.34\textwidth}p{0.58\textwidth}}
\toprule
Component & Produced by\\
\midrule
\endfirsthead
\toprule
Component & Produced by\\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Question and direction of the work & The author, as described above\\\addlinespace
First written proofs of Theorems \ref{thm:exist}--\ref{thm:growth} and of Corollary \ref{cor:brocard}; first Lean development for Theorems \ref{thm:exist} and \ref{thm:limit} and for the Pell argument of Corollary \ref{cor:brocard} & GPT Astra and Claude Fable, directed by the author\\\addlinespace
Lean proofs of Theorems \ref{thm:structure} and \ref{thm:growth} and of the analytic input of Corollary \ref{cor:brocard}; statement file and packaging of the formal development & Claude Fable and Claude Opus, run as coding agents\\\addlinespace
Checking of the written proofs and of every citation against its source & Claude Fable and Claude Opus; the author\\\addlinespace
Review of a complete draft, with suggested corrections & GPT Astra, at the author's request; each suggestion was checked by Claude Fable and Claude Opus before it was adopted or set aside\\\addlinespace
Literature search (Section \ref{sec:related}) & Claude, at the author's request\\\addlinespace
Numerical computations (Section \ref{sec:numerics}, Appendix \ref{app:small}) & Programs written by Claude Fable and Claude Opus; exact integer arithmetic for Appendix \ref{app:small}, for the entries of Table \ref{tab:pstar} up to $10^{6}$ and for the exhaustive searches; floating point with recorded margins elsewhere\\\addlinespace
Text of this paper, including the bibliography & Drafted by Claude Fable and Claude Opus from the verified material; read, corrected and approved by the author\\
\end{longtable}
\endgroup
\addtocounter{table}{-1}

\smallskip
\noindent\emph{Verification.} Theorems \ref{thm:exist}--\ref{thm:growth} and Corollary~\ref{cor:brocard} are proved in Lean~4 with Mathlib; the statements, which are short, are discussed in Section~\ref{sec:formal}. The development was checked mechanically by the Palomar registry (entry \texttt{PALOMAR-2026-12-19-000245}) and is archived on Zenodo (\href{https://doi.org/10.5281/zenodo.25443808}{doi:10.5281/zenodo.25443808}). The formal proofs of Theorems \ref{thm:limit} and \ref{thm:growth} do not follow the written proofs given here: they replace the two quoted analytic theorems by other arguments (Remarks \ref{rem:leanlimit} and \ref{rem:leangrowth}). For these two theorems the written and the formal proofs therefore rest on different analytic estimates, within the same decomposition into ranges, and each serves as a check on the other.

\smallskip
\noindent\emph{Responsibility.} No AI system is an author. The author has checked the statements and the arguments of this paper, takes full responsibility for its content, and is glad to answer questions about it.

\section{Preliminaries}\label{sec:prelim}

\subsection{Elementary reductions}
We reduce both questions to properties of the exponents $e_p$: the stopping prime to the numbers $A_n(b)$ of \eqref{eq:A}, and $G_n$ to sets of candidates.

\begin{lemma}[Legendre]\label{lem:legendre}
For every prime $p$,
\[
e_p=\sum_{k\ge1}\fl{\frac{n}{p^{k}}}=\frac{n-s_p(n)}{p-1},\qquad s_p(n)\le (p-1)\Bigl(1+\frac{\log n}{\log p}\Bigr).
\]
\end{lemma}

\begin{lemma}\label{lem:cube}
If $au^{2}=n!$ with $a,u$ positive, then $a\le u$ if and only if $a^{3}\le n!$.
\end{lemma}
\begin{proof}
$a\le u$ is equivalent to $a^{2}\le u^{2}$, hence to $a^{3}\le au^{2}=n!$.
\end{proof}

\begin{lemma}\label{lem:Amin}
Let $b\ge0$ be an integer and let $A_n(b)$ be as in \eqref{eq:A}.
\begin{enumerate}
\item $n!/A_n(b)$ is a perfect square $u_b^{2}$, and the primes dividing $\gcd(A_n(b),u_b)$ are exactly the candidates $p\le b$, each to the first power.
\item If $au^{2}=n!$ and every prime factor of $\gcd(a,u)$ is at most $b$, then $A_n(b)$ divides $a$.
\item $A_n(b)$ is non-increasing in $b$, and for $b\ge1$ we have $A_n(b)<A_n(b-1)$ if and only if $b$ is a candidate prime.
\end{enumerate}
Consequently a feasible pair with $\Pp(\gcd(a,u))\le b$ exists if and only if $A_n(b)^{3}\le n!$, and
\begin{equation}\label{eq:psA}
\ps(n)=\min\{b\ge0 : A_n(b)^{3}\le n!\}.
\end{equation}
\end{lemma}
\begin{proof}
(1) The exponent of $p$ in $n!/A_n(b)$ is $e_p$ if $e_p$ is even, $e_p-1$ if $e_p$ is odd and $p\le b$, and $0$ if $e_p$ is odd and $p>b$. All are even, and a prime is common exactly when $e_p$ is odd, $p\le b$ and $e_p-1\ge2$.

(2) Let $p$ be a prime with $e_p$ odd. Since $v_p(a)+2v_p(u)=e_p$, $v_p(a)$ is odd, so $p\mid a$. If moreover $p>b$, then $p\nmid u$ by hypothesis, so $v_p(a)=e_p$.

(3) Passing from $b-1$ to $b$ changes a factor only if $b$ is a prime with $e_b$ odd, and then replaces $b^{e_b}$ by $b$; this is a strict decrease exactly when $e_b\ge3$.

The last assertions follow from (1), (2) and Lemma~\ref{lem:cube}.
\end{proof}

\begin{lemma}[Normal pairs]\label{lem:normal}
For a set $S$ of candidates put
\[
a_S=\frac{A_n(0)}{\prod_{p\in S}p^{e_p-1}},\qquad n!=a_Su_S^{2}.
\]
Then $\gcd(a_S,u_S)=\prod_{p\in S}p$. For every feasible pair $(a,u)$ there is a set $S$ of candidates such that $(a_S,u_S)$ is feasible and $\gcd(a_S,u_S)$ divides $\gcd(a,u)$.
\end{lemma}
\begin{proof}
The first claim is proved as Lemma~\ref{lem:Amin}(1). Given a feasible $(a,u)$, let $S$ be the set of primes $p$ with $e_p$ odd that divide both $a$ and $u$; such $p$ has $e_p\ge3$. For $p$ with $e_p$ even we have $v_p(a_S)=0\le v_p(a)$; for $p\in S$, $v_p(a_S)=1\le v_p(a)$; for the remaining $p$ with $e_p$ odd, $p\nmid u$ and $v_p(a_S)=e_p=v_p(a)$. Hence $a_S\le a$, so $a_S^{3}\le n!$, and $\gcd(a_S,u_S)=\prod_{p\in S}p$ divides $\gcd(a,u)$.
\end{proof}

By Lemma~\ref{lem:normal}, $G_n$ is the minimum of $\prod_{p\in S}p$ over the sets $S$ of candidates with
\begin{equation}\label{eq:threshold}
\sum_{p\in S}W(p)\ \ge\ \Delta_n,\qquad W(p)=(e_p-1)\log p,\quad \Delta_n=\log A_n(0)-\tfrac13\log n!.
\end{equation}
In the same terms, \eqref{eq:psA} says that $\ps(n)$ is the first candidate at which the partial sums of $W$ over the candidates in increasing order reach $\Delta_n$ (and $\ps(n)=0$ if $\Delta_n\le0$).

\subsection{Two quoted results}
We use the prime number theorem in the form $\theta(z)=z+O(z/\log^{2}z)$ \cite[Theorem~6.9]{MV1}, Stirling's formula $\log n!=n\log n-n+O(\log n)$, and the following two theorems. The first is a quantitative form of Huxley's theorem~\cite{Huxley} on primes in intervals $(x,x+h]$ with $h\ge x^{7/12+\varepsilon}$; we quote it from the forthcoming third volume of Montgomery and Vaughan.

\begin{theorem}[Montgomery--Vaughan {\cite[Theorem~28.5]{MV3}}]\label{thm:MV}
There is a constant $c>0$ such that, if $G(x)\ge1$ and $x^{7/12}(\log x)^{c}\,G(x)^{7/2}\le h\le x$, then
\[
\psi(x+h)-\psi(x)=h+O\bigl(hR\bigr),\qquad R=G(x)^{-1}+\exp\Bigl(-\Bigl(\frac{\log x}{c\log\log x}\Bigr)^{1/3}\Bigr).
\]
\end{theorem}

We use Theorem~\ref{thm:MV} only in the proof of Lemma~\ref{lem:upper}, and only for $h\ge x^{4/5}/16$. A result of the same form with any exponent less than $1$ in place of $7/12$ would serve equally well, after the obvious changes in Section~\ref{sec:limit} (a smaller exponent in the definition of $K$ and a smaller $\varepsilon$ in Step~2 of the proof of Lemma~\ref{lem:lower}).

\begin{theorem}[Sander {\cite[Theorem~3]{Sander}}]\label{thm:Sander}
Let $J\ge1$ be an integer and $\varepsilon>0$. There is $c=c(J)>0$ such that for real $x$, $2\le P\le x^{1/J}$ and $0<\sigma_1,\dots,\sigma_J\le1$,
\begin{multline*}
\#\bigl\{p\le P:\ \{x/p^{j}\}<\sigma_j\ (1\le j\le J)\bigr\}\\
=\sigma_1\cdots\sigma_J\,\pi(P)+O\Bigl(\bigl(P^{1-c\Lambda}+P^{(J+2)/2+\varepsilon}x^{-1/2}\bigr)(\log x)^{4J}\Bigr),
\end{multline*}
where $\Lambda=(\log P/\log x)^{2}$ and the implied constant depends on $J$ and $\varepsilon$ only.
\end{theorem}

We apply Theorem~\ref{thm:Sander} with $x=n/2$, because for an integer $d\ge1$
\begin{equation}\label{eq:parity}
\fl{n/d}\ \text{is odd}\iff \{n/(2d)\}\ge\tfrac12 .
\end{equation}

\section{Existence of the stopping prime}\label{sec:exist}

\begin{proof}[Proof of Theorem~\ref{thm:exist}]
By Lemma~\ref{lem:Amin} a feasible pair exists if and only if $A_n(n)^{3}\le n!$, where $A_n(n)$ is the product of the primes with odd exponent. This product divides the product $n\#$ of all primes up to $n$, and $n\#\le4^{n}$ (by induction on $n$: for $m\ge1$ the product of the primes in $(m+1,2m+1]$ divides $\binom{2m+1}{m}\le4^{m}$, so $(2m+1)\#\le4^{m+1}\cdot4^{m}$, and $(2m+2)\#=(2m+1)\#$).

\emph{Large $n$.} We have $64^{171}\le171!$ by direct computation, and if $64^{n}\le n!$ with $n\ge171$ then $64^{n+1}\le 64\,n!\le(n+1)!$. Hence $A_n(n)^{3}\le 64^{n}\le n!$ for all $n\ge171$.

\emph{Middle range.} For $25\le n\le170$ the inequality $(n\#)^{3}\le n!$ holds; this is a finite computation with integers.

\emph{Small $n$.} For $1\le n\le24$ we compute $A_n(n)$ itself. The inequality $A_n(n)^{3}\le n!$ fails exactly for $n\in\{2,3,4,5,7,8,13\}$; see Appendix~\ref{app:small}.

Finally, if $\ps(n)=b>0$ then $A_n(b)^{3}\le n!<A_n(b-1)^{3}$ by \eqref{eq:psA}, so $b$ is a candidate prime by Lemma~\ref{lem:Amin}(3).
\end{proof}

The three finite computations in this proof are also carried out in the formal development (Section~\ref{sec:formal}).

\section{The stopping limit}\label{sec:limit}

The proof of Theorem~\ref{thm:limit} rests on the following estimate.

\begin{proposition}\label{prop:main}
Fix $t\ge1$ and let $b=\fl{tX}$. Then
\[
\frac{\log A_n(b)}{n}=\frac12\Bigl(\log\frac{n}{tX}+\gamma-\log2\Bigr)+o(1).
\]
\end{proposition}

We fix $t\ge 1$ and put
\[
T=tX,\quad b=\fl{T},\quad K=\lceil n^{1/10}\rceil,\quad Y=\frac{n}{2K}.
\]
For large $n$ we have $1\le b<\sqrt n<Y<n$. We split $\log A_n(b)$ according to $p\le b$, $b<p\le Y$ and $p>Y$. The first part is at most $\theta(b)=O(n^{1/3})$ and is negligible after division by $n$.

\subsection{The upper range \texorpdfstring{$p>Y$}{p > Y}}

\begin{lemma}\label{lem:upper}
We have
\[
\frac1n\sum_{\substack{p>Y\\ e_p\ \mathrm{odd}}}e_p\log p=\frac{H_K}{2}+O\bigl((\log n)^{-2}\bigr).
\]
\end{lemma}
\begin{proof}
For $p>Y$ we have $p^{2}>n$, so $e_p=\fl{n/p}$, and $p>Y$ is equivalent to $\fl{n/p}<2K$. For an integer $m$ with $1\le m<2K$, $\fl{n/p}=m$ holds exactly for $x<p\le x+h$, where $x=n/(m+1)$ and $h=x/m$. Hence the sum over $p$ in the lemma, without the factor $1/n$, equals
\[
\sum_{\substack{1\le m<2K\\ m\ \mathrm{odd}}}m\,\bigl(\theta(x+h)-\theta(x)\bigr),\qquad x=x_m,\ h=h_m .
\]
We apply Theorem~\ref{thm:MV} with $G(x)=(\log x)^{3}$. Since $m+1\le2K\le4n^{1/10}$ we have $n^{9/10}/4\le x\le n$ and $n^{4/5}/16\le h\le x$, so
\[
\frac{h}{x^{7/12}(\log x)^{c}G(x)^{7/2}}\ \ge\ \frac{n^{13/60}}{16(\log n)^{c+21/2}}\ \longrightarrow\ \infty,
\]
and the hypothesis holds for all $m$ once $n$ is large. As $\log x\asymp\log n$, both terms of $R$ are $O((\log n)^{-3})$, uniformly in $m$. Moreover $0\le\psi(z)-\theta(z)\ll\sqrt z\log z$, so replacing $\psi$ by $\theta$ changes the difference by $O(\sqrt n\log n)=O(h\,n^{-3/10}\log n)$. Thus
\[
\theta(x+h)-\theta(x)=h\bigl(1+O((\log n)^{-3})\bigr)
\]
uniformly in $m$. Since $mh/n=1/(m+1)$, dividing by $n$ and summing over the odd $m=2j+1$, $0\le j<K$, gives
\[
\sum_{j=0}^{K-1}\frac{1}{2j+2}\bigl(1+O((\log n)^{-3})\bigr)=\frac{H_K}{2}+O\Bigl(\frac{\log K}{(\log n)^{3}}\Bigr).\qedhere
\]
\end{proof}

\subsection{The lower range \texorpdfstring{$b<p\le Y$}{b < p <= Y}}

\begin{lemma}\label{lem:lower}
We have
\[
\frac1n\sum_{\substack{b<p\le Y\\ e_p\ \mathrm{odd}}}e_p\log p=\frac12\log\frac{Y}{T}+o(1).
\]
\end{lemma}
\begin{proof}
For $p>b$ we have $p>T\ge n^{1/3}$, so $e_p=\fl{n/p}+\fl{n/p^{2}}$. Let $I(p)\in\{0,1\}$ be the indicator of the event that $e_p$ is odd. By \eqref{eq:parity}, with $x=n/2$,
\begin{equation}\label{eq:I}
I(p)=1\iff \text{exactly one of } \{x/p\},\ \{x/p^{2}\}\ \text{is}\ <\tfrac12 .
\end{equation}

\emph{Step 1: replacing the weight.} Since $|e_p-n/p|\le1+n/p^{2}$,
\[
\frac1n\sum_{b<p\le Y}\Bigl|e_p-\frac np\Bigr|\log p\ \le\ \frac{\theta(Y)}{n}+\log n\sum_{k>b}\frac1{k^{2}}\ \ll\ \frac Yn+\frac{\log n}{b}=o(1).
\]
So it suffices to show, with $w(z)=(\log z)/z$,
\begin{equation}\label{eq:goal}
\sum_{b<p\le Y}\bigl(I(p)-\tfrac12\bigr)w(p)=o(1)\qquad\text{and}\qquad \sum_{b<p\le Y}w(p)=\log\frac YT+o(1).
\end{equation}

\emph{Step 2: one coordinate.} Apply Theorem~\ref{thm:Sander} with $J=1$, $\sigma_1=\tfrac12$ and $\varepsilon=\tfrac1{100}$. For $n^{2/5}\le P\le Y$ we have $P\le x$ and $\Lambda\ge(2/5)^{2}$ for large $n$. The second error term divided by $P$ is $P^{1/2+1/100}x^{-1/2}\ll n^{-41/1000}$, and the first divided by $P$ is at most $n^{-8c(1)/125}$. The factor $(\log x)^{4}$ is absorbed by these savings. Hence there is $\eta>0$ with
\begin{equation}\label{eq:one}
\#\{p\le P:\{x/p\}<\tfrac12\}=\tfrac12\pi(P)+O(Pn^{-\eta})\qquad(n^{2/5}\le P\le Y).
\end{equation}
Now fix $\delta=\min(\tfrac1{40},\tfrac\eta8)$ and $U=n^{1/2-\delta}$. Choosing $\delta$ after $\eta$ avoids any assumption on the size of the unknown constant $c(1)$.

\emph{Step 3: $b<p\le U$, two coordinates.} Apply Theorem~\ref{thm:Sander} with $J=2$ and $\varepsilon=\delta$. For $b\le P\le U$ we have $P\le\sqrt x$ for large $n$, and $\Lambda$ is bounded below by a positive constant because $b\asymp n^{1/3}$. The second error term divided by $P$ is $P^{1+\delta}x^{-1/2}\ll n^{-\delta/2-\delta^{2}}$. So, absorbing the factor $(\log x)^{8}$ again, there is $\kappa>0$ such that each count $N(\sigma_1,\sigma_2)$ of primes $p\le P$ with $\{x/p\}<\sigma_1$, $\{x/p^{2}\}<\sigma_2$ satisfies $N(\sigma_1,\sigma_2)=\sigma_1\sigma_2\pi(P)+O(Pn^{-\kappa})$ for $\sigma_1,\sigma_2\in\{\tfrac12,1\}$. By \eqref{eq:I} the number of $p\le P$ with $I(p)=1$ is
\[
N(\tfrac12,1)+N(1,\tfrac12)-2N(\tfrac12,\tfrac12)=\tfrac12\pi(P)+O(Pn^{-\kappa}).
\]
Here the right-hand side of \eqref{eq:I} is used as the definition of $I(p)$ for $p\le b$ as well; these primes cancel when we subtract the count at $P=b$.

\emph{Step 4: $U<p\le Y$, one coordinate with a changing sign.} Here the two-coordinate theorem is not available. Instead we split $(U,Y]$ into the intervals on which $q=\fl{n/p^{2}}$ is constant, namely $(\sqrt{n/(q+1)},\sqrt{n/q}\,]$ for $q\ge1$ and $(\sqrt n,\infty)$ for $q=0$. At most $1+n/U^{2}=O(n^{2\delta})$ of them meet $(U,Y]$. On such an interval $I(p)$ is the indicator of $\{x/p\}<\tfrac12$ if $q$ is odd and of $\{x/p\}\ge\tfrac12$ if $q$ is even. Let $(L,R]$ be the part of such an interval that lies in $(U,Y]$. Since $n^{2/5}\le U$, we may apply \eqref{eq:one} at $L$ and at any $z\in(L,R]$: the number of primes $p\in(L,z]$ with $I(p)=1$ is $\tfrac12(\pi(z)-\pi(L))+O(zn^{-\eta})$.

\emph{Step 5: partial summation.} Let $(L,R]$ be one of the pieces above (the single piece $(b,U]$ of Step~3, or one of the $O(n^{2\delta})$ pieces of Step~4), and let $D(z)=\sum_{L<p\le z}(I(p)-\tfrac12)$, so that $|D(z)|\ll zn^{-\alpha}$ with $\alpha=\kappa$ or $\alpha=\eta$. Then
\[
\sum_{L<p\le R}\bigl(I(p)-\tfrac12\bigr)w(p)=w(R)D(R)-\int_L^{R}D(z)w'(z)\,dz\ \ll\ n^{-\alpha}\log^{2}n,
\]
because $z|w'(z)|\le(1+\log z)/z$. Summing over the pieces gives $O((n^{-\kappa}+n^{2\delta-\eta})\log^{2}n)=o(1)$, since $2\delta<\eta$. This proves the first part of \eqref{eq:goal}.

\emph{Step 6: the main term.} From $\theta(z)=z+O(z/\log^{2}z)$ and partial summation,
\[
\sum_{b<p\le Y}\frac{\log p}{p}=\frac{\theta(Y)}{Y}-\frac{\theta(b)}{b}+\int_b^{Y}\frac{\theta(z)}{z^{2}}\,dz=\log\frac Yb+O\bigl((\log b)^{-1}\bigr),
\]
and $\log(T/b)=O(1/b)$. This proves the second part of \eqref{eq:goal} and the lemma.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:main} and of Theorem~\ref{thm:limit}}

\begin{proof}[Proof of Proposition~\ref{prop:main}]
By Lemmas \ref{lem:upper} and \ref{lem:lower} and the remark on $p\le b$,
\[
\frac{\log A_n(b)}{n}=\frac12\Bigl(H_K+\log\frac YT\Bigr)+o(1).
\]
Since $H_K=\log K+\gamma+o(1)$ and $Y=n/(2K)$, the terms $\log K$ cancel and the claim follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limit}]
By Stirling's formula, $\log(n!)/(3n)=\tfrac13(\log n-1)+o(1)$. With $\log(n/tX)=\tfrac23\log n-\log t$, Proposition~\ref{prop:main} gives for every fixed $t\ge1$
\begin{equation}\label{eq:sign}
\frac{\log A_n(\fl{tX})-\tfrac13\log n!}{n}=\frac12\Bigl(\gamma+\frac23-\log2-\log t\Bigr)+o(1)=\frac12\log\frac Ct+o(1).
\end{equation}
Let $1<s<C<v$. For large $n$ the left-hand side of \eqref{eq:sign} is positive at $t=s$ and negative at $t=v$. Thus $A_n(\fl{vX})^{3}\le n!$, and since $A_n$ is non-increasing (Lemma~\ref{lem:Amin}(3)), $A_n(b)^{3}>n!$ for all $b\le\fl{sX}$. By \eqref{eq:psA},
\[
\fl{sX}<\ps(n)\le\fl{vX}
\]
for all large $n$. Letting $s\uparrow C$ and $v\downarrow C$ proves the theorem. Note that no uniformity in $t$ is needed.
\end{proof}

\begin{remark}\label{rem:leanlimit}
The formal proof of Theorem~\ref{thm:limit} does not use Theorems \ref{thm:MV} and \ref{thm:Sander}. In the upper range it treats the intervals $\fl{n/p}=m$ with $m$ below a fixed power of $\log n$ by the prime number theorem $\psi(x)=x+O\bigl(x\exp(-c(\log x)^{1/10})\bigr)$ of the \textsc{PrimeNumberTheoremAnd} project~\cite{PNT}, used in the weaker form $\theta(x)=x+O(x/(\log x)^{A})$, and the remaining ones by Vaughan's identity with exponential sum bounds; in the lower range it approximates the parities of $\fl{n/p}$ and $\fl{n/p^{2}}$ by finite Fourier sums, and the resulting exponential sums over primes are again bounded by means of Vaughan's identity. It establishes the estimate of Proposition~\ref{prop:main} for $t>1$ only, which is all that the proof of Theorem~\ref{thm:limit} uses. Within the same decomposition into ranges, the two proofs use different analytic estimates.
\end{remark}

\section{The minimal common divisor}\label{sec:structure}

Recall $W(p)=(e_p-1)\log p$ and let $g(z)=(\log z)/(z-1)$.

\begin{lemma}\label{lem:W}
For every prime $p\le n$, $\ 0\le n\,g(p)-W(p)\le 3\log n$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:legendre}, $n\,g(p)-W(p)=\bigl(s_p(n)/(p-1)+1\bigr)\log p$, which lies between $0$ and $2\log p+\log n$.
\end{proof}

\begin{lemma}\label{lem:g}
For every integer $m\ge2$, $\ g(m)-g(m+1)\ge d/m^{2}$ with $d=\log2-\tfrac12>0$.
\end{lemma}
\begin{proof}
We have $-g'(z)=(\log z-1+1/z)/(z-1)^{2}$. The numerator is increasing for $z\ge1$ and equals $d$ at $z=2$, and $(z-1)^{2}\le m^{2}$ on $[m,m+1]$. Integrating $-g'$ over this interval gives the claim.
\end{proof}

\begin{lemma}[Ordering]\label{lem:order}
Fix $B>0$. For all sufficiently large $n$: if $p<q\le n$ are primes and $p\le BX$, then $W(p)>W(q)$.
\end{lemma}
\begin{proof}
By Lemmas \ref{lem:W} and \ref{lem:g}, since $g$ is decreasing and $q\ge p+1$,
\[
W(p)-W(q)\ \ge\ n\bigl(g(p)-g(p+1)\bigr)-3\log n\ \ge\ \frac{d\,n}{B^{2}X^{2}}-3\log n=\frac{d}{B^{2}}\,n^{1/3}-3\log n>0 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:structure}]
Fix $B>C$. Let $n$ be so large that $0<\ps(n)\le BX$ (Theorem~\ref{thm:limit}) and Lemma~\ref{lem:order} holds. Let $q_1<q_2<\cdots$ be the candidates and let $\ps(n)=q_k$. By the remark after \eqref{eq:threshold},
\[
\sum_{i<k}W(q_i)<\Delta_n\le\sum_{i\le k}W(q_i).
\]
By Lemma~\ref{lem:order}, each of $W(q_1),\dots,W(q_{k-1})$ exceeds $W(q)$ for every candidate $q\ge q_k$. So these are the $k-1$ largest values of $W$ on the set of candidates, and since $W>0$ there, every set $S$ of at most $k-1$ candidates has $\sum_{p\in S}W(p)\le\sum_{i<k}W(q_i)<\Delta_n$. So every $S$ satisfying \eqref{eq:threshold} has at least $k$ elements, and then $\prod_{p\in S}p\ge q_1\cdots q_k$. Equality holds for $S=\{q_1,\dots,q_k\}$, which satisfies \eqref{eq:threshold} and corresponds to $a=A_n(\ps(n))$. By Lemma~\ref{lem:normal} this proves the theorem.
\end{proof}

\begin{remark}\label{rem:17496}
The analogue of Theorem~\ref{thm:structure} fails for general integers, so its proof must use a property of factorials such as Lemma~\ref{lem:order}. For $N=17\,496=2^{3}3^{7}$, taking the primes in increasing order leads to $N=6\cdot54^{2}$ with $\gcd(6,54)=6$, whereas $N=24\cdot27^{2}$ satisfies $24\le27$ and has $\gcd(24,27)=3$. For factorials the exponents decrease fast enough along the primes to exclude this.
\end{remark}

\section{Growth of \texorpdfstring{$G_n$}{G\_n}}\label{sec:growth}

\begin{proposition}\label{prop:cand}
For every fixed $t>0$,
\[
\sum_{\substack{p\le tX\\ p\ \mathrm{candidate}}}\log p=\frac{tX}{2}+o(X).
\]
\end{proposition}
\begin{proof}
Fix $0<\tau<t$. For large $n$ every prime $p\le tX$ has $e_p\ge\fl{n/p}\ge3$, and for $\tau X<p\le tX$ we have $p^{4}>n$, so
\[
e_p=\fl{n/p}+\fl{n/p^{2}}+\fl{n/p^{3}},\qquad 0\le\fl{n/p^{3}}\le \tau^{-3}.
\]
Split $(\tau X,tX]$ at the points where $\fl{n/p^{3}}$ changes; this gives at most $1+\fl{\tau^{-3}}$ intervals, a number independent of $n$. On each of them $e_p$ is odd exactly when $\fl{n/p}+\fl{n/p^{2}}$ has a prescribed parity.

Apply Theorem~\ref{thm:Sander} with $x=n/2$, $J=2$, $\varepsilon=\tfrac18$ and $\tau X\le P\le tX$. Then $P\le\sqrt x$ for large $n$, $\Lambda\to\tfrac19$ uniformly, and the second error term divided by $P$ is $P^{9/8}x^{-1/2}\ll n^{-1/8}$. As in Step~3 of the proof of Lemma~\ref{lem:lower}, the factor $(\log x)^{8}$ being absorbed again, there is $\eta>0$ such that the number of $p\le P$ for which $\fl{n/p}+\fl{n/p^{2}}$ is odd equals $\tfrac12\pi(P)+O(Xn^{-\eta})$, and the same holds for ``even''. Taking differences at the endpoints, on every initial segment of each of the intervals above the number of candidates differs from half the number of primes by $O(Xn^{-\eta})$. By partial summation with the weight $\log p$,
\[
\sum_{\substack{\tau X<p\le tX\\ p\ \mathrm{candidate}}}\log p=\tfrac12\bigl(\theta(tX)-\theta(\tau X)\bigr)+O(Xn^{-\eta}\log n)=\tfrac12(t-\tau)X+o(X).
\]
The candidates $p\le \tau X$ contribute between $0$ and $\theta(\tau X)=\tau X+o(X)$. Dividing by $X$, letting $n\to\infty$ and then $\tau\downarrow0$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growth}]
Let $0<s<C<v$. For large $n$ we have $sX<\ps(n)<vX$ by Theorem~\ref{thm:limit}, and $\log G_n$ is the sum of $\log p$ over the candidates $p\le\ps(n)$ by Theorem~\ref{thm:structure}. By Proposition~\ref{prop:cand}, $\liminf\log G_n/X\ge s/2$ and $\limsup\log G_n/X\le v/2$. Let $s\uparrow C$ and $v\downarrow C$.
\end{proof}

\begin{remark}\label{rem:leangrowth}
The formal proof of Proposition~\ref{prop:cand} does not use Theorem~\ref{thm:Sander}; it reuses, at the scale $n^{1/3}$, the exponential sum bound already established for Theorem~\ref{thm:limit}.
\end{remark}

\section{An application to the Brocard--Ramanujan equation}\label{sec:brocard}

Brocard~\cite{Brocard1,Brocard2} and Ramanujan~\cite{Ramanujan} asked for the solutions of $n!+1=m^{2}$. The known ones are $n=4,5,7$; there are no others with $n\le10^{9}$ \cite{BerndtGalway}, and an unpublished computation of Epstein and Glickman~\cite{EpsteinGlickman} reports none with $n\le10^{15}$. Overholt~\cite{Overholt} showed that a weak form of Szpiro's conjecture, which follows from the $abc$ conjecture, implies that the number of solutions is finite. Corollary~\ref{cor:brocard} does not bound the number of solutions; it locates any large solution in the sequence of solutions of a Pell equation. Two recent developments bear on it, and we state them before the proof.

First, the conclusion of Corollary~\ref{cor:brocard} for square-free $D$ is contained in a preprint of Anand~\cite{Anand}, first posted in October 2026. Write $n!=qs^{2}$ with $q$ square-free, let $(\xi,\zeta)$ be the fundamental solution of $x^{2}-qy^{2}=1$, and let $m+s\sqrt q=(\xi+\zeta\sqrt q)^{k}$. Anand states that $k\in\{1,2\}$ for all sufficiently large solutions, and derives this from an asymptotic formula for the sum of $e_p\log p$ over the primes $p$ with $e_p$ odd. The general case follows from this one: if $D=qt^{2}$, then $(x,y)\mapsto(x,ty)$ identifies the positive solutions of $x^{2}-Dy^{2}=1$ with the positive solutions of $x^{2}-qy^{2}=1$ whose second coordinate is divisible by $t$; these are the powers of the least of them, so the index of $(m,z)$ among the solutions for $D$ divides $k$. We learned of this preprint in a literature search made after the proofs and the formalization reported here were complete, and we have not checked its arguments. Corollary~\ref{cor:brocard} should therefore be read as a second derivation, by a different route, of a statement due to Anand.

Second, in December 2026 machine-checked proofs of the $abc$ conjecture and of Beal's conjecture were posted \cite{OpenAI}, as were machine-checked derivations of consequences of the former \cite{Prizmic}; together with Overholt's result this would give the finiteness. Several preprints then announced proofs, formalized in Lean, that $n=4,5,7$ are the only solutions, obtained by specializing a height inequality from \cite{OpenAI}; see \cite{Berish,Onishi}. At the time of writing none of this has been refereed, and we have not examined these proofs. If they are confirmed, there is no solution to which Corollary~\ref{cor:brocard} applies, and it remains only as an illustration of how Theorem~\ref{thm:growth} can be used.

\begin{proof}[Proof of Corollary~\ref{cor:brocard}]
By Theorem~\ref{thm:growth} there is $N\ge2$ such that $\log G_n>2\log n$, hence $\gcd(a,u)>n^{2}$ for every feasible pair, whenever $n\ge N$. Let $n\ge N$, $n!+1=m^{2}$ and $n!=Dz^{2}$ with $m\ge1$, $D\ge2$, $z\ge1$. Then $m^{2}-Dz^{2}=1$; in particular $D$ is not a square. Let $(x_j,y_j)$, $j\ge1$, be the positive solutions of $x^{2}-Dy^{2}=1$, defined by $x_j+y_j\sqrt D=(x_1+y_1\sqrt D)^{j}$. Then $(m,z)=(x_j,y_j)$ for some $j\ge1$, and we must show $j\le2$.

Put $A=Dy_1^{2}$, so that $x_1^{2}=A+1$, and $U=y_j/y_1$. Expanding the $j$-th power,
\[
U=\sum_{\substack{1\le i\le j\\ i\ \mathrm{odd}}}\binom ji x_1^{\,j-i}A^{(i-1)/2}\equiv j\,x_1^{\,j-1}\pmod A,
\]
so $U$ is an integer, $n!=AU^{2}$, and since $\gcd(x_1,A)=1$,
\begin{equation}\label{eq:gcdj}
\gcd(A,U)=\gcd(A,j)\le j.
\end{equation}
Suppose $j\ge3$. The sequence $y_j/y_1$ is increasing and $y_3/y_1=3x_1^{2}+A=4A+3$, so $U\ge A$ and $(A,U)$ is a feasible pair. Hence $\gcd(A,U)>n^{2}$. On the other hand $x_1+y_1\sqrt D\ge1+\sqrt2$ gives $m=x_j\ge\tfrac12(1+\sqrt2)^{j}\ge2^{j-1}$, while $m^{2}=n!+1\le n^{n}$, so $j\le1+(n\log n)/(2\log 2)\le n^{2}$. This contradicts \eqref{eq:gcdj}. Therefore $j\le2$, and $(x_2,y_2)=(x_1^{2}+Dy_1^{2},2x_1y_1)$.
\end{proof}

As stated, the corollary concerns $n\ge N$ with an unspecified $N$ and so does not cover the three known solutions. For these the argument applies directly: by Theorem~\ref{thm:exist} there is no feasible pair for $n=4,5,7$, so the case $j\ge3$ of the proof cannot occur. Both remaining cases do occur: for $n=7$ and $D=5040$ we have $(m,z)=(71,1)=(x_1,y_1)$, while for $D=35$ we have $(x_1,y_1)=(6,1)$ and $(m,z)=(71,12)=(x_2,y_2)$.

\section{Numerical data}\label{sec:numerics}

Table~\ref{tab:pstar} lists $\ps(n)$ for $n=10^{k}$. The values were obtained from \eqref{eq:psA} by comparing $3\log A_n(b)$ with $\log n!$ in $80$-bit floating point arithmetic; in every case the difference at the stopping prime and at the preceding candidate exceeds $10^{2}$ in absolute value, far above the accumulated rounding error. For the four entries with $n\le10^{6}$ the two inequalities $A_n(\ps(n))^{3}\le n!<A_n(\ps(n)-1)^{3}$ were also verified with exact integers.

\begin{table}[ht]
\caption{The stopping prime at powers of ten.}\label{tab:pstar}
\begin{tabular}{rrr}
\toprule
$n$ & $\ps(n)$ & $\ps(n)/n^{1/3}$\\
\midrule
$10^{3}$ & $17$ & $1.7000$\\
$10^{4}$ & $59$ & $2.7385$\\
$10^{5}$ & $73$ & $1.5727$\\
$10^{6}$ & $211$ & $2.1100$\\
$10^{7}$ & $311$ & $1.4435$\\
$10^{8}$ & $733$ & $1.5792$\\
\bottomrule
\end{tabular}
\end{table}

Individual values of $\ps(n)/n^{1/3}$ fluctuate considerably. This is to be expected. The threshold is decided by terms of order $n$ in a comparison of quantities of order $n\log n$, and a single prime $p$ near $n^{1/3}$ contributes either about $(n/p)\log p\asymp n^{2/3}\log n$ or almost nothing to $\log A_n(b)$, according to the parity of $e_p$. Suppose, heuristically, that the parities of the $e_p$ with $p>b=Cn^{1/3}$ behave like independent fair coins. Then $\log A_n(b)$ has standard deviation about $\tfrac n2\bigl(\sum_{p>b}(\log p/p)^{2}\bigr)^{1/2}$, and by \eqref{eq:sign} this corresponds to a standard deviation of about
\begin{equation}\label{eq:sd}
C\Bigl(\sum_{p>Cn^{1/3}}\frac{\log^{2}p}{p^{2}}\Bigr)^{1/2}\asymp n^{-1/6}(\log n)^{1/2}
\end{equation}
for $\ps(n)/n^{1/3}$. For $n=10^{4}$ and $n=10^{6}$ the left-hand side of \eqref{eq:sd} is $0.59$ and $0.32$, and all entries of Table~\ref{tab:pstar} are within two such deviations of $C$. We stress that \eqref{eq:sd} is a heuristic and that nothing of this kind is proved here.

\begin{table}[ht]
\caption{The ratio $\ps(n)/n^{1/3}$ for random $n\in[10^{k},10^{k+1}]$; recall $C=1.7345\ldots$}\label{tab:bands}
\begin{tabular}{rrrrrr}
\toprule
$k$ & sample size & mean & median & minimum & maximum\\
\midrule
$3$ & $400$ & $1.347$ & $1.356$ & $0.000$ & $2.782$\\
$4$ & $400$ & $1.471$ & $1.481$ & $0.490$ & $2.840$\\
$5$ & $300$ & $1.555$ & $1.577$ & $0.785$ & $2.418$\\
$6$ & $200$ & $1.614$ & $1.599$ & $0.979$ & $2.335$\\
$7$ & $60$ & $1.669$ & $1.685$ & $1.295$ & $2.105$\\
\bottomrule
\end{tabular}
\end{table}

The convergence is visible on average. Table~\ref{tab:bands} reports the ratio for $n$ drawn uniformly at random from $[10^{k},10^{k+1}]$. These values were computed in the same way as those of Table~\ref{tab:pstar}; over the $1360$ samples the smallest difference at the stopping prime or at the preceding candidate is $2.17$ in absolute value.

The mean increases towards $C$ and the spread decreases with $k$. The standard deviations of the five samples are $0.55$, $0.41$, $0.30$, $0.24$, $0.17$; the heuristic \eqref{eq:sd}, in root mean square over the same samples, gives $0.65$, $0.48$, $0.36$, $0.26$, $0.19$.

For every $n\le10^{6}$ we also checked the three statements listed below, in double precision. The program updates $\log A_n(0)$ and $\log A_n(n)$ from each $n$ to the next and recomputes both from scratch, by correctly rounded summation, at every hundredth value of $n$. At most $1400$ additions are made to either sum between two recomputations, and none of the sums involved exceeds $1.3\cdot10^{7}$, where double precision numbers are spaced less than $2\cdot10^{-9}$ apart; so the accumulated rounding error stays below $10^{-5}$. Every comparison with a margin below $10^{-5}$ is decided with exact integers. This was needed only for $n=1$, where equality holds: for $n\ge2$ the smallest margin in any of the comparisons involved is $1.4\cdot10^{-3}$, attained at $n=839\,779$.
\begin{enumerate}
\item A feasible pair fails to exist only for the seven values of Theorem~\ref{thm:exist}.
\item We have $\ps(n)=0$ for exactly $147$ values of $n$, the largest being $n=86\,049$.
\item Whenever $\ps(n)=q_k$ is the $k$-th candidate and $k\ge2$, each of $W(q_1),\dots,W(q_{k-1})$ exceeds $W(q)$ for every candidate $q\ge q_k$; the smallest margin is $2.07$, attained at $n=27$.
\end{enumerate}
Property~(3) is what the proof of Theorem~\ref{thm:structure} uses (for $k\le1$ nothing is needed), so the formula of that theorem holds for every $n\le10^{6}$ for which $G_n$ is defined. (One cannot ask for more: at $n=65$ the stopping prime is $q_3=11$ and $W(11)<W(13)$, so $W(q_k)$ itself need not dominate the later candidates.) Finally, with exact integers we enumerated all pairs $(a,u)$ with $au^{2}=n!$ and $a\le u$ for $n\le50$, and for $n\le400$ we determined the minimum over all sets $S$ of candidates in the sense of Lemma~\ref{lem:normal} by an exhaustive search that discards only branches which cannot improve the minimum; the resulting values of $\ps(n)$ and $G_n$ agree with \eqref{eq:psA} and with the formula of Theorem~\ref{thm:structure}. The programs are part of the archive~\cite{Archive}.

\section{Formal verification}\label{sec:formal}

Theorems \ref{thm:exist}--\ref{thm:growth} and Corollary~\ref{cor:brocard} have been proved in Lean~4 \cite{Lean} (version 4.37.0-rc2) on top of Mathlib \cite{Mathlib} (commit \texttt{ef744b5}). The development is public~\cite{Archive}.

\subsection{What a reader needs to check}
A formal proof guarantees that the formal statement holds; whether that statement is the one claimed in the paper remains a matter of reading. The statements and all definitions they depend on are collected in a single file, \texttt{Challenge.lean}, of $165$ lines, which imports only Mathlib. In that file each proof is replaced by the placeholder \texttt{sorry}; the proofs are in \texttt{Solution.lean} and the files it imports. The definitions of \texttt{Challenge.lean} are literal transcriptions of ours:

\begin{center}
\begin{tabular}{ll}
\toprule
This paper & \texttt{Challenge.lean}\\
\midrule
$(a,u)$ feasible, in the form $au^{2}=n!$, $a^{3}\le n!$ (Lemma \ref{lem:cube}) & \texttt{Feasible n a u}\\
$e_p$ & \texttt{exponent n p}\\
candidates & \texttt{candidates n}\\
$A_n(b)$, formula \eqref{eq:A} & \texttt{cutValue n b}\\
product of the candidates $p\le b$ & \texttt{cutGcd n b}\\
$\ps(n)$ in the form \eqref{eq:psA} & \texttt{stop n}, \texttt{stoppingPrime n}\\
solutions $(m,z)$ of $m^{2}=Dz^{2}+1$ with $z\ge1$ & \texttt{PositivePell D m z}\\
the fundamental solution $(x,y)$, the one with least $y$ & \texttt{Fundamental D x y}\\
the two alternatives of Corollary \ref{cor:brocard} & \texttt{FirstTwo D x y m z}\\
\bottomrule
\end{tabular}
\end{center}

\noindent The nine theorems of that file correspond to our results as follows.

\begin{center}
\begin{tabular}{p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}}
\toprule
Result & Lean name\\
\midrule
Theorem \ref{thm:exist}, first part & \texttt{feasible\_exists\_iff}, \texttt{stop\_exists\_iff}\\
Theorem \ref{thm:exist}, second part & \texttt{positive\_stop\_candidate}\\
Theorem \ref{thm:limit} & \texttt{stoppingPrime\_limit}\\
$\ps(n)$ is eventually a candidate prime & \texttt{stop\_eventually\_candidate}\\
Theorem \ref{thm:structure} & \texttt{minimal\_gcd\_eventually}\\
Theorem \ref{thm:growth} & \texttt{log\_minimal\_gcd\_limit}, together with \texttt{minimal\_gcd\_eventually}\\
$\gcd(a,u)>n^{2}$ for large $n$ & \texttt{large\_gcd\_eventually}\\
Corollary \ref{cor:brocard} & \texttt{brocard\_first\_two}\\
\bottomrule
\end{tabular}
\end{center}

\noindent Three points of reading deserve mention. First, the formal definition of $\ps(n)$ is the cutoff characterization \eqref{eq:psA}, with the search restricted to $b\le n$, which loses nothing because $A_n(b)=A_n(n)$ for $b\ge n$. Its agreement with Definition~\ref{def:main} is Lemma~\ref{lem:Amin}, which is proved in this paper but is not among the formalized statements; the theorem \texttt{minimal\_gcd\_eventually}, on the other hand, states the minimality over all feasible pairs directly. Second, for the seven exceptional $n$, where $\ps(n)$ is not defined, \texttt{stop n} is \texttt{none} and \texttt{stoppingPrime n} is $0$ by convention; this does not affect the asymptotic statements. Third, \texttt{log\_minimal\_gcd\_limit} is stated for \texttt{cutGcd n (stoppingPrime n)}, which equals $G_n$ for large $n$ by \texttt{minimal\_gcd\_eventually}, and its limit is written $\exp(\gamma+2/3)/4$, which is $C/2$.

\subsection{Checks}
The proofs use only the three standard axioms of Lean (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The repository at commit \texttt{ff2ba67} was verified mechanically by the Palomar registry (entry \texttt{PALOMAR-2026-12-19-000245}),\footnote{\url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-19-000245&version=1}} which rebuilds the project in isolation, compares the proved statements with those of \texttt{Challenge.lean}, and replays the proofs in independent kernels. With the precompiled Mathlib cache, a full build takes a few minutes.

\subsection{Scope}
The formal proof of Theorem~\ref{thm:exist} follows Section~\ref{sec:exist}; its finite computations are carried out inside the Lean kernel. The numerical data of Section~\ref{sec:numerics}, the values of $\ps(n)$ and $G_n$ in Appendix~\ref{app:small} and the heuristic \eqref{eq:sd} are not formalized. As explained in Remarks \ref{rem:leanlimit} and \ref{rem:leangrowth}, the formal proofs follow a different analytic route from the proofs in Sections \ref{sec:limit} and \ref{sec:growth}; in particular they do not depend on the unpublished source \cite{MV3}. The development includes thirteen files of the \textsc{PrimeNumberTheoremAnd} project~\cite{PNT}, under its Apache~2.0 licence.

\section{Final remarks}\label{sec:final}

\begin{enumerate}
\item \emph{Explicit thresholds.} Our proofs give no explicit thresholds, because the constants in Theorems \ref{thm:MV} and \ref{thm:Sander} are not explicit. By the computations of Section~\ref{sec:numerics}, the formula of Theorem~\ref{thm:structure} holds for every $n\le10^{6}$ for which $G_n$ is defined, and it may hold for all such $n$. To make Corollary~\ref{cor:brocard} explicit it would suffice to find an explicit $N$ with $G_n>n^{2}$ for all $n\ge N$.
\item \emph{Second-order behaviour.} Table~\ref{tab:bands} suggests that $\ps(n)/n^{1/3}$ approaches $C$ from below on average, with fluctuations of the size predicted by \eqref{eq:sd}. It would be interesting to identify the next term and to prove a limiting distribution for the fluctuations.
\item \emph{Other sequences.} The same questions make sense for central binomial coefficients and for products of consecutive integers; the ordering property of Lemma~\ref{lem:order} is the step that has to be re-examined.
\item \emph{Brocard.} In Corollary~\ref{cor:brocard} the cases $j=1$ and $j=2$ remain. Anand~\cite{Anand} gives spacing and counting bounds for the solutions with $j=2$, and the preprints \cite{Berish,Onishi} announce that there is no solution with $n>7$ (Section~\ref{sec:brocard}). We do not know whether the structure of feasible pairs can exclude the two cases directly.
\end{enumerate}

\section*{Acknowledgements}
The author has no conflicts of interest to declare. This work received no funding.

\appendix
\section{Small values of \texorpdfstring{$n$}{n}}\label{app:small}

Table~\ref{tab:small} gives $\ps(n)$ and $G_n$ for $n\le24$, computed with exact integers; $G_n$ was found by exhaustive search over all pairs $(a,u)$ with $au^{2}=n!$. A dash means that no feasible pair exists.

\begin{table}[ht]
\caption{Stopping prime and minimal common divisor for $n\le24$.}\label{tab:small}
\begin{tabular}{r|rrrrrrrrrrrr}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12\\
$\ps(n)$ & 0 & -- & -- & -- & -- & 0 & -- & -- & 2 & 0 & 0 & 3\\
$G_n$ & 1 & -- & -- & -- & -- & 1 & -- & -- & 2 & 1 & 1 & 3\\
\midrule
$n$ & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24\\
$\ps(n)$ & -- & 3 & 5 & 5 & 5 & 5 & 5 & 0 & 7 & 3 & 7 & 0\\
$G_n$ & -- & 6 & 10 & 10 & 10 & 5 & 5 & 1 & 21 & 6 & 42 & 1\\
\bottomrule
\end{tabular}
\end{table}

\enlargethispage{15pt}


\begin{thebibliography}{99}\sloppy

\bibitem{Tao} B. Alexeev, E. Conway, M. Rosenfeld, A. V. Sutherland, T. Tao, M. Uhr and K. Ventullo, \emph{Decomposing a factorial into large factors}, Math. Comp., published electronically 15 October 2026, \href{https://doi.org/10.1090/mcom/4249}{doi:10.1090/mcom/4249}; arXiv:2503.20170.

\bibitem{Anand} P. Anand, \emph{The arithmetic of the Brocard--Ramanujan equation}, preprint, version 4, 20 November 2026, Zenodo, \href{https://doi.org/10.5281/zenodo.24406204}{doi:10.5281/zenodo.24406204}; first version, under the title \emph{Unconditional Pell--Galois obstructions, CM Frey reduction, and unified Artin sieves for the Brocard--Ramanujan problem}, 15 October 2026, \href{https://doi.org/10.5281/zenodo.23401104}{doi:10.5281/zenodo.23401104}.

\bibitem{Berend} D. Berend, \emph{On the parity of exponents in the factorization of $n!$}, J. Number Theory \textbf{64} (1997), no.~1, 13--19.

\bibitem{Berish} A. Berish, \emph{A proof of the Brocard--Ramanujan conjecture}, preprint, version 2, 15 December 2026, Zenodo, \href{https://doi.org/10.5281/zenodo.25237706}{doi:10.5281/zenodo.25237706}.

\bibitem{BerndtGalway} B. C. Berndt and W. F. Galway, \emph{On the Brocard--Ramanujan Diophantine equation $n!+1=m^{2}$}, Ramanujan J. \textbf{4} (2000), no.~1, 41--42.

\bibitem{Brocard1} H. Brocard, \emph{Question 166}, Nouv. Corresp. Math. \textbf{2} (1876), 287.

\bibitem{Brocard2} H. Brocard, \emph{Question 1532}, Nouv. Ann. Math. (3) \textbf{4} (1885), 391.

\bibitem{Broughan} K. A. Broughan, \emph{Asymptotic order of the square-free part of $n!$}, Integers \textbf{2} (2002), Paper A10.

\bibitem{BroughanCasey} K. A. Broughan and R. J. Casey, \emph{Harmonic sets and the harmonic prime number theorem}, Bull. Austral. Math. Soc. \textbf{71} (2005), no.~1, 127--137.

\bibitem{Chen} Y.-G. Chen, \emph{On the parity of exponents in the standard factorization of $n!$}, J. Number Theory \textbf{100} (2003), no.~2, 326--331.

\bibitem{ChenZhu} Y.-G. Chen and Y.-C. Zhu, \emph{On the prime power factorization of $n!$}, J. Number Theory \textbf{82} (2000), no.~1, 1--11.

\bibitem{Lean} L. de Moura and S. Ullrich, \emph{The Lean 4 theorem prover and programming language}, in: Automated Deduction -- CADE 28, Lecture Notes in Comput. Sci. 12699, Springer, 2021, 625--635.

\bibitem{EpsteinGlickman} A. Epstein and J. Glickman, \emph{brocard}, software and report of a search up to $10^{15}$, \url{https://github.com/jhg023/brocard}, 2020.

\bibitem{Huxley} M. N. Huxley, \emph{On the difference between consecutive primes}, Invent. Math. \textbf{15} (1972), 164--170.

\bibitem{PNT} A. Kontorovich, T. Tao et al., \emph{PrimeNumberTheoremAnd}, Lean~4 project, \url{https://github.com/AlexKontorovich/PrimeNumberTheoremAnd}, commit \texttt{471f10c}.

\bibitem{Levy} D. Levy, \emph{On the sizes of the maximal prime powers divisors of factorials}, Commun. Math. \textbf{34} (2026), no.~1, \href{https://doi.org/10.46298/cm.17290}{doi:10.46298/cm.17290}.

\bibitem{LucaStanica} F. Luca and P. St\u{a}nic\u{a}, \emph{On the prime power factorization of $n!$}, J. Number Theory \textbf{102} (2003), no.~2, 298--305.

\bibitem{Ma} Ma Yicen, \emph{Weighted equidistribution of factorial prime valuations in fixed power bands}, preprint, arXiv:2609.37460, 2026.

\bibitem{Mathlib} The mathlib Community, \emph{The Lean mathematical library}, in: Proc. 9th ACM SIGPLAN Int. Conf. on Certified Programs and Proofs (CPP 2020), ACM, 2020, 367--381.

\bibitem{MV1} H. L. Montgomery and R. C. Vaughan, \emph{Multiplicative Number Theory I. Classical Theory}, Cambridge Stud. Adv. Math. 97, Cambridge Univ. Press, 2007.

\bibitem{MV3} H. L. Montgomery and R. C. Vaughan, \emph{Multiplicative Number Theory III}, book draft dated 11 December 2025, \url{https://personal.science.psu.edu/rcv4/Vol3/Vol3.pdf}.

\bibitem{OEIS} OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences}, \url{https://oeis.org}, sequences A055204, A055230 and A374988.

\bibitem{Onishi} Y. Onishi, \emph{The Brocard--Ramanujan equation via the cyclic comparison}, preprint and Lean package, 15 December 2026, Zenodo, \href{https://doi.org/10.5281/zenodo.25240922}{doi:10.5281/zenodo.25240922}.

\bibitem{OpenAI} OpenAI, repository \texttt{openai/math}, \url{https://github.com/openai/math}; manuscripts and Lean formalizations \emph{The abc conjecture} (added 12 December 2026) and \emph{Beal's conjecture and primes of order three} (added 14 December 2026).

\bibitem{Overholt} M. Overholt, \emph{The Diophantine equation $n!+1=m^{2}$}, Bull. London Math. Soc. \textbf{25} (1993), no.~2, 104.

\bibitem{Prizmic} M. V. Prizmic, \emph{OEIS conjecture proofs and unconditional Lean proofs of abc consequences from OpenAI's abc theorem}, software and manuscripts, snapshot of 13 December 2026, Zenodo, \href{https://doi.org/10.5281/zenodo.25134529}{doi:10.5281/zenodo.25134529}.

\bibitem{Ramanujan} S. Ramanujan, \emph{Question 469}, J. Indian Math. Soc. \textbf{5} (1913), 59.

\bibitem{Sander} J. W. Sander, \emph{Prime power divisors of binomial coefficients}, J. reine angew. Math. \textbf{430} (1992), 1--20.

\bibitem{SanderParity} J. W. Sander, \emph{On the parity of exponents in the prime factorization of factorials}, J. Number Theory \textbf{90} (2001), no.~2, 316--328.

\bibitem{Archive} A. \.{I}. Tekin, \emph{Stopping prime and minimal gcd of the decompositions $n!=au^{2}$: Lean~4 formalization and programs}, \url{https://github.com/ataibrahimtekin/factorial-stopping-prime}, commit \texttt{ff2ba67}; archived on Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.25443808}{doi:10.5281/zenodo.25443808}.

\end{thebibliography}
\end{document}